\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\per}{\operatorname{per}}
\newcommand{\cdotset}{\{1,2,3,4\}}
\title{Extending independent triples in four-partite graphs\thanks{Computer-assisted proof. The accompanying rational certificates and verification code are part of the proof. See Section~\ref{sec:check} for replication and the final paragraph for AI use.}}
\author{LISOP\\[2pt]\small\href{https://orcid.org/0009-0005-9283-8613}{ORCID: 0009-0005-9283-8613}}
\date{Revised 4 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Suppose each part of a four-partite graph has $r$ vertices and the union of the open neighborhoods of the endpoints of every edge has size at most $r$. An independent triple meeting three distinct parts has, on average, at least $r/4$ extensions to an independent transversal. We prove the corresponding inequality for arbitrary positive vertex weights, answering the four-part case of Sinity's Question~9.7. Equality holds exactly for two families, up to splitting vertices: four equal classes with conflicts within classes, and a cyclic arrangement of half-parts. Four rational certificates on at most six sampled positions give the inequality and explicit squared-error bounds on the directional degrees.
\end{abstract}

\section{The extension problem}
An independent transversal chooses one vertex in each part and contains no edge. To estimate how many such choices there are, one can first count independent choices on fewer parts. A natural question is how many ways a typical partial choice can be completed. The missing part matters: a single partial choice can have no completion at all.

Let $G$ be a finite simple graph with four independent parts $V_i$, $i\in\cdotset$. Each vertex has positive weight, and the weights in each part sum to one. Write $w(S)$ for the sum of weights in $S$. Assume the \emph{union condition}
\begin{equation}\label{eq:union}
 w(N(u)\cup N(v))\le 1\qquad(uv\in E(G)),
\end{equation}
where $N$ denotes the open neighborhood. Sample one vertex independently from each part according to its weights. Let $p(I)$ be the probability that the vertices in the parts indexed by $I$ are independent. Put
\[
 x=\tfrac14\sum_{|I|=3}p(I),\qquad y=p(\cdotset),\qquad
 d=\tfrac16\sum_{i<j}(1-p(\{i,j\})).
\]
Thus $6d$ is the expected number of edges on the four sampled vertices.

\begin{theorem}\label{thm:main}
Under \eqref{eq:union}, $y\ge x/4$. Up to permuting parts, equality holds exactly in the following systems. All listed edges are complete between the indicated sets; there are no other edges.
\begin{enumerate}
\item \emph{Four classes.} Each part is partitioned into four sets of weight $1/4$, indexed by colors. Vertices of distinct parts are adjacent precisely when their colors agree.
\item \emph{Ring.} Each part $i$ is partitioned into $A_i,B_i$ of weight $1/2$ each. Join $B_i$ to $A_{i+1}$, with indices modulo four.
\end{enumerate}
\end{theorem}

In the equal-weight case let $T_k$ count independent $k$-sets meeting $k$ distinct parts, each part having size $r$. Since $x=T_3/(4r^3)$ and $y=T_4/r^4$, the assertion is $16T_4\ge rT_3$. Each full transversal extends four triples, so the average number of extensions is $4T_4/T_3$ when $T_3>0$. Both examples satisfy \eqref{eq:union} with equality on every edge. In the first, the colors must be distinct; in the second, the cyclic word of choices cannot contain $BA$, leaving two words on the cycle and four on a path of length two. Thus their respective triples $(d,x,y)$ are
\begin{equation}\label{eq:ex}
 (1/4,3/8,3/32)\quad\text{and}\quad(1/6,1/2,1/8).
\end{equation}
In particular the factor $1/4$ is sharp. For equal weights, the four classes require $4\mid r$ and the ring requires $2\mid r$. Conversely, these divisibility conditions suffice to construct the respective partitions. Thus for odd $r$ we have $16T_4\ge rT_3+1$ by integrality.

\paragraph{Previous results.}
Sinity~\cite[Question 9.7]{S} asks for which $k,n$ the mean independent probabilities on $k$ and $k-1$ parts satisfy $q_k\ge (1-(k-1)/n)q_{k-1}$ under the union condition. Here $n$ counts parts. Theorem~\ref{thm:main} treats $k=n=4$, where $q_3=x$ and $q_4=y$. Theorem 3.6 of~\cite{S} covers $k=4$ for $n\ge6$. The separate lower bounds $x\ge3/8$ and $y\ge3/32$ from~\cite[Theorem 3.5]{S} are both strict on the ring, although the comparison is tight there. Our argument does not require either bound.

Meng~\cite[Theorem 1 and Section 2]{M} proves the comparison for four parts under the stronger condition $w(N(v))\le1/2$ for every vertex. Indeed, doubling our weights gives Meng's normalization $Z=16y$, $\sum_i Z_i=32x$, and $8Z\ge\sum_i Z_i$ is exactly the desired inequality. The four-part argument there builds on BeiningWu's counting argument as recorded in~\cite[Section 6.1]{BW}. The four-class example has weighted degree $3/4$ everywhere.

Another special case assigns four colors of total weight one each, with edges precisely between like colors in different parts. The matrix $A$ of color weights by part is doubly stochastic. Here $y=\per A$ and $4x=\sigma_3(A)$, the sum of all third-order subpermanents. Thus the comparison becomes the Holens--\DJ okovi\'c inequality $16\per A\ge\sigma_3(A)$. See He et al.~\cite[Eq.~(8)]{I} for a sum-of-squares proof and McBee~\cite[Theorem 1]{Mc} for a proof with equality classification. The two matrices up to row and column permutations are the uniform matrix and $(I+C)/2$ for a four-cycle permutation matrix $C$. These give exactly the examples in~\eqref{eq:ex}.

For a graph outside both special cases, take a path on five vertices in parts $1,2,3,4,1$ with weights $(2,1,2,1,2)/6$, filling each part with an isolated vertex of the remaining weight. The four union weights are $5/6,1,1,5/6$. The second vertex has neighbor weight $2/3$, and the first three vertices violate transitivity of equality of colors.

\section{Separation by edge density}
The two examples suggest different degree statistics. Select a part uniformly, sample a vertex $v$ in it, and order the three remaining parts uniformly. Let $a,b,c$ be the weights of neighbors of $v$ in these parts, respectively, and let $s=a+b+c$. Define
\[
 R=\E[(s-1/2)^2+(a^2-a/2)^2],\qquad
 K=\E[(a-1/4)^2+(b-1/4)^2+(c-1/4)^2].
\]
The ring has $R=0$, while the four classes have $K=0$. We prove the following stronger bounds, which also separate the equality cases.

\begin{theorem}\label{thm:quant}
Writing $D=y-x/4$, we have
\begin{align*}
 d\le7/40&\quad\Longrightarrow\quad D\ge10^{-4}R\ge10^{-4}(3d-1/2)^2,\\
 d\ge7/40&\quad\Longrightarrow\quad D\ge10^{-7}K\ge3\cdot10^{-7}(d-1/4)^2.
\end{align*}
\end{theorem}

We use affine forms $L_t=y-3/32-t(x-3/8)$, all vanishing on the four classes. On the ring, $L_t=(1/4-t)/8$. Hence one cannot prove $L_t\ge0$ globally with $t>1/4$. Restricting the edge density allows such slopes away from the ring. The numerical breakpoints below are convenient rational choices; no optimality is asserted for them.

\begin{lemma}[Finite certificate calculation]\label{lem:cert}
For each row in Table~\ref{tab:cert}, $L_t$ is a sum of nonnegative terms on the indicated interval. For the first row, one term dominates $10^{-4}R$. For each of the next two rows, one term multiplied by $\beta_t=(1/4-u)/(t-u)$ dominates $10^{-7}K$, where $u=183/2000$.
\end{lemma}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llrrrr@{}}\toprule
File stem & Interval for $d$ & $t$ & Linear & Blocks & Keys\\\midrule
\texttt{H-certP} & $[0,7/40]$ & $1/4$ &1874&40&1067\\
\texttt{G-certJL} & $[7/40,187/1000]$ & $1258395897/5000000000$ &6016&39&1067\\
\texttt{G-certH} & $[187/1000,1]$ & $2515742559/10000000000$ &1785&33&1067\\
\texttt{E-cert} & $[0,1]$ & $183/2000$ &171&18&116\\\bottomrule
\end{tabular}
\caption{Rational certificates. Keys count entries accumulated in the residual dictionary of \texttt{verify.py}, including those with final coefficient zero.}\label{tab:cert}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:quant} given Lemma~\ref{lem:cert}]
The first row gives $D=L_{1/4}$ directly. For $d\ge7/40$ choose either applicable middle row. Since $u<1/4<t$, we have $0<\beta_t<1$ and
\[
 D=(1-\beta_t)L_u+\beta_t L_t\ge 10^{-7}K.
\]
Both arguments apply at $7/40$. Finally $\E a=\E b=\E c=d$, so the remaining inequalities follow from nonnegativity of variance.
\end{proof}

\paragraph{Existence of independent triples.} The average in Section~1 is always defined. Independence on four parts implies independence on each triple, so $y\le x$. Combining this with the last row of Table~\ref{tab:cert} gives
\[
 (1-u)x\ge 3/32-3u/8,\qquad x\ge 951/14536>0.
\]

\section{Equality}
\begin{proof}[Proof of Theorem~\ref{thm:main} given Theorem~\ref{thm:quant}]
Only necessity for equality remains. Because all weights are positive, a zero expected square forces the corresponding identity for every vertex and every ordering of the other parts. We also use positivity to conclude that nested vertex sets of equal weight coincide.

\emph{The range $d\le7/40$.} We have $s=1/2$ and $a(a-1/2)=0$ in every ordering. Hence each vertex has all its neighbors in a single part and has neighbor weight $1/2$. We now use the structure argument of Meng~\cite[Section 5]{M}. Partition $V_i$ into sets $S_{ij}$ according to the part $j$ of the neighbors. Every neighbor of a vertex in $S_{ij}$ belongs to $S_{ji}$, since it has a neighbor in $V_i$. The edge weight between $S_{ij}$ and $S_{ji}$, summing products of endpoint weights, is both $w(S_{ij})/2$ and $w(S_{ji})/2$. Each nonempty set has weight at least $1/2$, since a vertex on the opposite side has that much neighbor weight there.

Join two parts if there is an edge between them. Every degree in this graph on four parts is one or two. A part of degree one has a single set of weight one, as does its partner, so the pair is isolated. This leaves another isolated pair. Each pair has independent probability $1/2$; a triple contains exactly one full pair. Thus $x=1/2$ and $y=1/4$, contradicting equality. Otherwise the graph of parts is a four-cycle. Each set weighs $1/2$, forcing all edges between facing sets, as required.

\emph{The range $d\ge7/40$.} Every vertex has neighbor weight $1/4$ in each other part. As in~\cite[Lemma 3.1 and Section 3.2]{S}, for an edge $uv$ the union in~\eqref{eq:union} has weight $1/4$ in each endpoint part and at least $1/4$ in each remaining part. Thus in each remaining part the two neighborhoods coincide. In particular any two-edge path across three parts closes to a triangle. Starting with any edge, choose a common neighbor in each of the two remaining parts; these are adjacent by the triangle property.

For the resulting clique $v_1,\ldots,v_4$, let $C_i$ be the common neighborhood in part $i$ of the other three clique vertices. It weighs $1/4$ and contains $v_i$. If $z\in C_i$ and $j\ne i$, choose $k\notin\{i,j\}$. The edge $zv_k$ shows that the neighbors of $z$ in part $j$ are precisely $C_j$. Thus the four sets form a complete four-partite component. Removing it leaves all remaining directional degrees unchanged. Repeating gives exactly four components.
\end{proof}

\section{The certificate calculation}\label{sec:check}
We give the verification rules in detail so that the finite calculation can be checked without trusting an optimizer. We follow the fixed-part version of flag algebra calculations~\cite{Raz} used in~\cite[Section 3.2, Eq.~(3.3)]{S}. In particular, sampling is with replacement. There is no limit in the number of vertices.

\subsection{Nonnegative expressions}
Uniformly permute the four parts, now indexed from zero for the code. A row list $r$ specifies one independent draw per position from the indicated part, conditional on this permutation. For two sets $P,N$ of position pairs define the event indicator
\[
 B(r,P,N)=\prod_{ij\in P} A_{ij}\prod_{ij\in N}(1-A_{ij}),
\]
where $A_{ij}$ is adjacency of the two draws. Unspecified pairs impose no restriction. For example, the event of three pairwise nonadjacent draws in rows $(0,1,2)$ has mean $x$. A multiplier $m$ is either one or $\eta(d-h)$ with $\eta\in\{-1,1\}$ and $h$ rational. Its sign is checked at both interval endpoints.

Each JSON file stores a slope (\texttt{lambda}), a list \texttt{linear} of positive coefficients with their terms, and a list \texttt{squares} of matrix blocks. Rational values are integers or fraction strings. The three types of linear terms are
\begin{align*}
 \texttt{density}:&\quad \E B, &\texttt{cut}:&\quad m\E B,\\
 \texttt{slack}:&\quad \E[B(1-w(N(u)\cup N(v)))].&&
\end{align*}
The last term specifies positions for $u,v$ whose pair belongs to $P$, so it is nonnegative by~\eqref{eq:union}. The fields after the type are $r,P,N$, followed where needed by $\eta,h$ or the two positions.

For a block first draw the root positions $r$. Conditional on the part permutation and the actual root values, let $f_i$ be the probability that specified edges occur on the roots and a list of fresh draws, minus a rational bias. This defines $f_i$ even when the root event fails. The block contributes
\begin{equation}\label{eq:block}
 m\,\E[B(r,P,N)(Tf)^{\mathsf T}Y(Tf)].
\end{equation}
The fields are $r,P,N$, a list of triples (fresh rows, required edges, bias), and $Y$. The low-density file also stores $T$ as rows of (index, coefficient) pairs; elsewhere $T$ is the identity. Optional final fields are $\eta,h$. Each $Y$ is checked symmetric and positive definite by rational $LDL^{\mathsf T}$ elimination with strictly positive pivots. The root event involves only root positions.

\subsection{Verification of the identities}
\begin{proof}[Proof of Lemma~\ref{lem:cert}]
For each file, subtract its terms from $L_t$. The following rules reduce the difference to coefficients of edge products.
\begin{enumerate}
\item For the slack term, let $Z_i$ be a fresh draw from part $i$. Conditional on all existing draws and the permutation, the slack equals
\[
 \sum_{i=0}^3\Pr(Z_i\notin N(u)\cup N(v)\mid\text{existing data})-3.
\]
This follows by summing the four complementary masses. Each event introduces two required nonedges with the same fresh position.
\item Expand the quadratic form in~\eqref{eq:block}. Treat a constant as the probability of the empty event times that constant. For a product of two probabilities keep the same roots and permutation, and give each factor its own fresh positions. Conditional independence gives the product exactly. For instance, two tests that a fresh draw from the same part is adjacent to the root give $a^2$, even if that part consists of a single vertex.
\item To multiply a term by $d$, append two new positions and require their edge. Average over the six unordered pairs of distinct parts. Conditional on the permutation and every previous draw, this average edge probability is $d$.
\item Expand each nonedge as $1-A_{ij}$. Use $A_{ij}^2=A_{ij}$ and discard products containing a same-part edge. Remove isolated positions, which integrate to one. No distinctness constraints on sampled vertices are introduced.
\item Group products by the partition of positions into parts and the edge set, up to simultaneous relabeling. For this, sort occupied parts by size and try every order among ties and every ordering of positions within each part. With the positions numbered from zero, encode an edge $i<j$ by bit $j(j-1)/2+i$. Store the sorted sizes and the least resulting bit mask. Equal keys give a part-preserving bijection up to a permutation of the parts. Such a permutation extends to all four parts, so the expectations agree.
\end{enumerate}
The finite computation in \texttt{verify.py} gives the counts in Table~\ref{tab:cert} and zero rational coefficient for every key. This proves the asserted identities; linear independence of the expectations is unnecessary.

For the extra bounds use the first block in each of the first three files. Each has one root, no edge conditions on it, and $m=1$. In the low-density file coordinates 1 and 6 of $Tf$ (counting from one) are $s-1/2$ and $a^2-a/2$. Specifically, with zero-based flag indices, $f_0=1$, $(f_1,f_2,f_3)=(a,b,c)$ and $f_{10}=a^2$. The indicated rows give $f_1+f_2+f_3-f_0/2$ and $f_{10}-f_1/2$. In both middle files the vector contains $a-1/4,b-1/4,c-1/4$. The calculation in \texttt{check\_extra.py} checks these coordinates and verifies by the same pivot test that
\[
 Y-10^{-4}I\succ0\quad\text{in the first file},\qquad
 \beta_tY-10^{-7}I\succ0\quad\text{in each middle file}.
\]
Keeping only the displayed coordinates in the resulting squared norms proves the remaining assertions.
\end{proof}

\paragraph{Reproduction.} The source archive contains four JSON files and two Python files in \texttt{anc/}. From the extracted archive root run \texttt{python3 -I anc/check\_extra.py} with Python 3.10 or later, standard library only, assertions enabled. This runs the identity checks first, then the three strengthened matrix checks. The expected output includes a global \texttt{PASS} and three lines reporting the shifted matrix bounds. The four data files are essential to the proof.

\paragraph{How the certificates were found.} A numerical semidefinite search used patterns on up to six positions, together with the interval multipliers. A tight example forces each positive term to vanish. For the ring, possible feature vectors on that example were evaluated and the rows of $T$ chosen in their orthogonal complement by rational elimination. This allows a positive definite matrix on the reduced coordinates. The search used Clarabel, followed by rational correction of the coefficient equations. The verification above uses only the resulting exact data. Early search and checking scripts adapted routines from Sinity's \texttt{computations/union/four\_rows\_short\_check.py}~\cite{Code}. The supplied checker was written separately.

The split at $187/1000$ separates a range where a one-sided density constraint sufficed in the search from a transition interval where we used both endpoints. In the transition interval we also corrected residual coefficients by adding event terms. For example, a negative multiple $-cM$ of an edge product can be written as $c(1-M)-c$; partition $1-M$ according to the first missing edge and deduct $c$ from the constant term. This can introduce many small rational coefficients. Their signs are checked exactly.

\section{Formal verification and scope}
The \href{https://github.com/LISOP9527/four-part-transversals/tree/v2.0.0}{accompanying Lean source archive (release v2.0.0)} formalizes Theorem~\ref{thm:main}, including both directions of the equality classification, and the equal-weight counting inequality. It uses Lean 4.37.1 and mathlib, adapting parts of Sinity's Lean development in the repository cited in~\cite{Code}. The entry points are \texttt{Four.Graph.four\_part} and \texttt{Four.Graph.count\_four}. The former takes a finite vertex type, a part assignment, real weights and an adjacency relation, with the hypotheses of Section~1. The latter counts independent choices on each set of parts.

Lean checks generated integer witnesses for all four bounds using \texttt{decide +kernel}. The proof establishes the identities and nonnegativity from the witnesses without assuming correctness of the generator or the Python checker. For equality it extracts necessary degree conditions directly from the quadratic forms. This avoids the two explicit constants of Theorem~\ref{thm:quant}, whose verification remains in \texttt{anc/check\_extra.py}. The formalization does not certify the correspondence between the JSON encoding and the generated data. The axiom audit for both entry points lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Methodology and disclosure.} LISOP initiated an experiment in automated mathematical research and requested cross-checks. GPT-6.3 Astra agents selected the problem from the literature, developed the argument, implemented the computations and formalization, searched for prior work and drafted this text. Separate sessions of the same model reviewed the argument and wrote additional checkers. A Gemini Neon review of the public first version prompted clarifications about positivity, divisibility and the certificate calculation. LISOP followed the counting interpretation, the ring example and the interpolation argument, but did not personally inspect or run the code or verify the entire proof. No external human review is claimed.


\begin{thebibliography}{9}
\bibitem{I} G. He, J. Li, R. Zuo, X. Zeng and Z. Yang, \emph{IneqAgent: Agentic inequality proving in Lean with symbolic computation}, \href{https://arxiv.org/abs/2610.20681v1}{arXiv:2610.20681v1} (2026).
\bibitem{Mc} J. McBee, \emph{Permanent monotonicity in order four via flags of the Birkhoff polytope}, \href{https://hexagonmath.org/2612.01345v1}{Hexagon 2612.01345v1} (2026).
\bibitem{M} Z. Meng, \emph{A deletion inequality for independent transversals in at most six rows}, \href{https://hexagonmath.org/2612.08945v1}{Hexagon 2612.08945v1} (2026).
\bibitem{Raz} A. A. Razborov, \href{https://doi.org/10.2178/jsl/1203350785}{Flag algebras}, \emph{J. Symbolic Logic} \textbf{72} (2007), 1239--1282.
\bibitem{BW} Sinity, \emph{Counting independent transversals: maximum degree two, or at most eight rows}, \href{https://hexagonmath.org/2612.06302}{Hexagon 2612.06302} (2026).
\bibitem{S} Sinity, \emph{Independent transversals under a union condition}, \href{https://hexagonmath.org/2612.06339v8}{Hexagon 2612.06339v8}, internal version 12 (2026).
\bibitem{Code} Sinity, \href{https://github.com/Sinity/independent-transversals/tree/ab9bf6b0d1b4daed3f7e96d00bee83f2c207dbb1/computations/union}{\emph{Independent transversals}, computational materials}, directory \texttt{computations/union}, revision \texttt{ab9bf6b0d1b4}.
\end{thebibliography}
\end{document}